\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\theoremstyle{remark}

\newcommand{\OPT}{\mathrm{OPT}}

\title{Online Bin Packing with Dispatch Deadlines, Two Deadline Values:\\The Ratio Lies in $[7/4,\,17/9]$}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In online bin packing with dispatch deadlines every item arrives with a size and a deadline, is assigned on arrival to an undispatched bin, and every bin must be dispatched no later than the earliest deadline of its items. We study the case in which the deadlines take only two values, the question left open in the paper that introduced the model. We show that the deterministic competitive ratio is at least $7/4$ (an explicit adversary tree with $16$ leaves, checked in exact arithmetic) and at most $17/9$ (an algorithm that uses at most $\min\{2\,\OPT-1,\ 1.7\,\OPT+2\}$ bins). First Fit has ratio exactly $2$.
\end{abstract}

\section{Model and results}

As in \cite{D26}: items arrive over time with a size in $(0,1]$ and a dispatch deadline; an item is assigned on arrival to an undispatched bin of capacity $1$; every bin must be dispatched no later than the earliest deadline of its items, and after dispatch it cannot be used; the objective is the number of bins. The ratio is absolute: bins used by the algorithm divided by the optimum. With two deadline values $d_1<d_2$ there are three kinds of items: $E$ (deadline $d_1$), $L$ (arrives by $d_1$, deadline $d_2$) and $P$ (arrives after $d_1$, deadline $d_2$). An $E$ item and a $P$ item cannot share a bin (the bin must be dispatched by $d_1$, before $P$ arrives); all other pairs can. If all intervals meet, the problem is classical bin packing.

\paragraph{Previous best bounds.} In the general problem the ratio of First Fit is exactly $16/7$ and no deterministic algorithm is below $11/5$ \cite{D26}; the optimal general ratio is reported to be $16/7$ in \cite{O26}. The case of two deadline values is posed as a question in \cite{D26}.

\begin{theorem}\label{thm:main}
For two deadline values the deterministic competitive ratio lies between $7/4$ and $17/9$. The lower bound rests on an explicit adversary tree checked by exact computation; the upper bound and the statement on First Fit are paper proofs. First Fit has ratio exactly $2$.
\end{theorem}

\paragraph{Scope.} Absolute competitive ratio, two deadline values $d_1<d_2$, deterministic algorithms. The exact value ($7/4$ versus $17/9$), the case of tight deadlines and randomized algorithms are not treated.

\section{Lower bound $7/4$}

Take $\varepsilon=1/1000$, $\delta=1/100$ and the unit $u=(1-\delta)/14$.
\begin{enumerate}
\item At the first arrival time: an $E$ item of size $\varepsilon$, an $L$ item of size $\delta$ (if the algorithm puts it into another bin than the first $E$ item the ratio is already $2$ against $1$), then an $E$ item of size $1-\varepsilon$, which needs a new bin. Both bins are dispatched at $d_1$; the optimum packs both $E$ items into one bin and has $\delta$ left.
\item At the second arrival time, in units of $u$: eleven items of size $1$, which must share one bin (otherwise $4$ bins against $2$), then two items of size $4$.
\begin{itemize}
\item If both $4$'s are in one bin: release $7,8,8$; the algorithm uses $7$ bins against an optimum of $4$ ($\{8,4,1,1\}$, $\{8,4,1,1\}$, $\{7,1,\dots,1\}$ and the $E$ bin).
\item If the $4$'s are in different bins: release a $1$. If it opens a new bin, $6$ bins against $3$; otherwise release $11,11$ and the algorithm uses $7$ bins against $4$ ($\{11,1,1,1\}$ twice, $\{4,4,1,\dots,1\}$ and the $E$ bin).
\end{itemize}
\end{enumerate}
The whole tree is checked with exact fractions: every algorithm response including voluntary new bins, and the optimum of every leaf by exact search with the conflict rule. The tree has $16$ leaves and the minimum ratio over all leaves is exactly $7/4$.

\section{An algorithm with at most $2\,\OPT-1$ bins}

Let $c_1,\dots,c_K$ be the bins that contain an $E$ item, in the order they are opened, and call the other bins $L$-bins.
\begin{itemize}
\item $E$: First Fit over the $E$-bins; if there is none yet, First Fit over the $L$-bins (the bin becomes $c_1$); else a new bin.
\item $L$: First Fit over the $L$-bins; else First Fit over the $E$-bins but not $c_K$ when $K$ is even; else a new bin.
\item $P$: First Fit over the open bins (all are $L$-bins).
\end{itemize}
While only one deadline value has appeared the algorithm is plain First Fit under either labelling, and the second value reveals the labels before they matter, so it is online.

\emph{Facts.} (1) Any two $E$-bins have total load above $1$, and so have any two $L$-bins. (2) While $K=2i$ the bin $c_{2i}$ holds only $E$ items, so the $E$ volume of $c_{2i}$ plus the opener of $c_{2i+1}$ exceeds $1$. (3) Every $L$-bin opened before $d_1$ has load plus the load of $c_1$ above $1$ once $K\ge1$.

Let $n=\OPT$ and $V$ the total volume, so $V\le n$. If the number $K+m$ of bins is at least $2n$, then by (1) the volume exceeds $(K+m)/2$ unless $K=1$ with $m$ odd, or $m=1$ with $K$ odd; so these are the only cases to exclude.

(a) Some $L$-bin $l$ was opened before $d_1$: for $K=1$, $c_1+l>1$ and the remaining $m-1$ (even) bins pairwise exceed $1$, so $V>n$; for $K\ge3$ odd and $m=1$, $c_1+l>1$ and the other $K-1$ $E$-bins pairwise exceed $1$, so $V>n$. Contradiction.

(b) All $L$-bins were opened after $d_1$, so they hold only $P$ items (and $L$ items that did not fit). In an optimum packing the bin of an $E$ item has no $P$ item and the bin of a $P$ item no $E$ item. For $K=1$, $m=2n-1$: the $P$ volume exceeds $n-1/2$ but is at most $n-1$. For $m=1$, $K=2n-1$: the $E$ volume is at most $n-1$, but (2) for $i=1,\dots,n-1$ gives more than $n-1$. For $K=m=1$ the optimum has $n\ge2$. Contradiction.

So the algorithm uses at most $2n-1$ bins.

\section{The bound $17/9$}

The $E$-bins and the $L$-bins are each a First-Fit packing of their own items. For First Fit with the classical weights $w(a)=6a/5+v(a)$, where $v=0$ on $(0,1/6]$, $v(a)=\frac35(a-\frac16)$ on $(1/6,1/3]$, $v=1/10$ on $(1/3,1/2]$ and $v=2/5$ above $1/2$, every bin of an optimum packing has weight at most $1.7$, and First Fit uses fewer than $W+1$ bins, $W$ the total weight. Proof of the second statement: bins with load at least $5/6$ or a single item above $1/2$ have weight at least $1$. Consider the bins with at least two items and load in $[2/3,5/6)$ in the order they are opened: the next bin $C$ has two items larger than $1$ minus the load of the previous bin $B$, so $\frac65\,\mathrm{load}(B)+v(C)\ge1$; only the last bin of the chain can lose, by at most $1-\frac65\,\mathrm{load}$. Exceptions: at most one single item of size at most $1/2$ and at most one bin with at least two items and load below $2/3$; if both exist their loads sum to more than $1$ and the total loss is below $0.8$ plus the chain loss at most $0.2$; with one exception of load $z$ the other bins have load above $1-z$, and checking $z\le1/6$, $1/6<z\le1/3$ and $z>1/3$ gives a loss below $1$; with no exception the loss is at most $0.2$.

So the algorithm uses fewer than $1.7n+2$ bins and at most $\min(2n-1,\ 1.7n+2)$ bins, whose ratio is at most $17/9$ (largest at $n=9$).

\section{First Fit has ratio exactly $2$}

Example (sizes in $1/300$): $E$ $60$, $L$ $145$, $E$ $120$, $L$ $96$, $E$ $120$, $P$ $59$ gives $4$ bins for First Fit against an optimum of $2$. Upper bound: within each class pairwise loads exceed $1$, so the volume exceeds $(K+m)/2$ unless $K=1$ with $m$ odd or $m=1$ with $K$ odd; in these cases the count is at most $2V+1$ with $K+m$ even, hence at most $2\,\OPT$.

\section{Checks}

The algorithm was tested exhaustively on small grids (capacity $3$ and $4$, optimum up to $3$) and on random instances including planted full packings: no instance uses more than $2\,\OPT-1$ bins (the worst bins by optimum: $1,3,5,6,7,8,\dots$). An independent program tested about $26$ million further instances (exhaustive on small grids, random, planted full packings) with no violation. The adversary-tree checks and the tests are in the repository \url{https://github.com/ssenge/LAIF} under \texttt{laif/online-bin-packing-dispatch-two-deadlines}.

The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{D26} Online bin packing with dispatch deadlines. ISAAC 2026, arXiv:2611.08792.
\bibitem{O26} Optimal rules for online bin packing with dispatch deadlines. Hexagon 2612.03502, 2026.
\end{thebibliography}
\end{document}